\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,longtable,array,upquote,microtype}
\hypersetup{hidelinks,pdftitle={Sign matrices near Hadamard matrices: levels, stalls and repair},
 pdfauthor={Patrick Farrell}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\tr}{^{\mathsf T}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dH}{d_{\mathrm H}}
\newcommand{\dst}{D_{\mathrm{st}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\repobase}{https://github.com/paf0186/math/blob/4639c1c1ab370a61d6800783bf4d81f86a7eaec1}
\newcommand{\levelsfile}[2]{\href{\repobase/hadamard/near-miss/levels/#1}{#2}}
\newcommand{\tensorfile}[2]{\href{\repobase/hadamard/repair-library/tensor-repair/#1}{#2}}
\newcommand{\klinefile}[2]{\href{\repobase/hadamard/kline-completions/#1}{#2}}
\title[Sign matrices near Hadamard matrices]{Sign matrices near Hadamard matrices: levels, stalls and repair}
\author{Patrick Farrell}
\email{patrick@mulberrytree.us}
\date{}

\begin{document}
\begin{abstract}
One approach to the Hadamard conjecture is to construct a nearly
orthogonal sign square or a partial Hadamard matrix at each multiple
of four, then repair the square or complete the array. Young and
Kline construct partial matrices with few rows missing. We measure
the gap to a Hadamard matrix in Gram error and repair cost.
For multiples \(n\ge12\) of four, at Gram error \(16n\) either
two edits suffice or the nonorthogonal pairs form perfect matchings
on both axes.
Matchings require at least \(n\) edits and a peak error of at least
\(2n^2+32\) along any repair by single flips. We give a three-edit
test above \(16n\). Among multiples of four \(n\ge8\), \(32\)
is the first order with a matching square for which no choice of
one row per pair extends. Tensoring with a Hadamard matrix preserves
this failure for a repeated choice but can reduce normalized edit
cost. Our Hadamard truncations have error \(n^{2+o(1)}\).
At the prescribed widths our separated sign completions of
Kline's arrays have error \(n^{7/3+o(1)}\).
\end{abstract}
\maketitle

\section{Introduction}
For every positive multiple \(n\) of four, the Hadamard conjecture
asks for \(n\) mutually orthogonal sign rows of length \(n\)
\cite[Section 1]{Young}. One approach is to construct a square
of signs \(\pm1\) whose rows are nearly orthogonal, then repair
it by changing entries. One can also start with a partial Hadamard
matrix of \(n-d\) orthogonal rows and try to add the missing \(d\).

Young \cite[Theorem 1]{Young} constructs partial Hadamard matrices
with deficit \(d=O(n^{3/4})\). Kline \cite[Theorem 1]{Kline}
reduces the deficit to at most \(n^{2/3}(\log n)^\eps\) for each
fixed \(\eps>0\) and all sufficiently large multiples of four.
A deficit of this size need not allow completion. Kline's two-block
arrays are maximal, meaning that no sign row is orthogonal to all
their rows \cite[Section 5]{Kline}. Under the same conditions on
\(\eps\) and \(n\), he also constructs maximal arrays of every
prescribed deficit between \(n^{2/3}(\log n)^\eps\) and \(cn\)
for an absolute \(c>0\) \cite[Theorem 1]{KlineSizes}.

For a sign square \(X\) of order \(n\), we measure the failure of
orthogonality by the Gram error \(E(X)\). Write
\[
 A=XX\tr-nI,\qquad B=X\tr X-nI,\qquad
 E(X)=\norm{A}_F^2=\norm{B}_F^2
     =\sum_{i\ne j}\ip{X_i}{X_j}^2 .
\]
The sum counts ordered pairs. The equality of the two norms follows
by expanding the traces.

In his study of robust forms of the conjecture, Henriksson
\cite[Question 10.2]{Hen} asks how small \(E\) must be to guarantee
repair by a bounded number of entry changes. For \(4\mid n\) and
\(n\ge12\), it suffices to construct a sign square with \(E<16n\).
There is then a unique Hadamard matrix within two entries, and
strictly improving single flips reach it \cite[Theorem 1.1]{Farrell}.

Kline studies recovery of a fixed Hadamard matrix. By counting
Hadamard matrices within distance \(d\) of a sign square for
\(n\le d\le n^2\), he shows that \(O(n^2/\log n)\) uniformly
sampled entries determine the matrix with high probability
\cite[Theorems 1.1 and 1.2]{Local}. He gives polynomial-time
algorithms for recovery from random erasures or sign flips
\cite[Theorems 1 and 2]{Recovery}. The Gram error test requires
no prior assumption that a Hadamard matrix exists.

For \(4\mid n\) and \(n\ge12\), Section~\ref{sec:threshold}
determines when single flips stall at \(E=16n\). Either there
is a unique two-entry repair or the nonorthogonal pairs form
perfect matchings on both axes. In this matching case no
rectangle reversal lowers the error. Every repair costs at least
\(n\) edits, and every path of single flips to a Hadamard matrix
reaches error at least \(2n^2+32\). This peak is attainable
whenever \(n\) edits suffice. Above \(16n\), Section~\ref{sec:levels}
tests for a three-entry repair, determines its possible error
levels and classifies repairs for a positive cut of four rows
at \(32(n-4)\).

Keeping one row of each matched pair gives a partial Hadamard
matrix. Among multiples of four \(n\ge8\), \(32\) is
the first order at which every such choice can fail to extend
(Section~\ref{sec:transversal}). Tensoring a fixed choice with a
Hadamard matrix of order \(t\) multiplies both the maximum number
of addable rows and the shortfall by \(t\).
If all entries may change, Section~\ref{sec:tensor} gives a
fractional lower bound on the edit cost divided by \(t^2\).
For the all-ones square of order eight, a factor of order twelve
reduces the cost per block from \(22\) to \(64/3\).

Section~\ref{sec:explicit} compares explicit constructions with
the threshold. Truncating a Hadamard matrix of a slightly larger
order as in Theorem~\ref{th:trunc} gives error \(n^{2+o(1)}\).
For Kline's two-block arrays we append sign rows without requiring
orthogonality. With the parameters of Theorem~\ref{th:supplied}
and fixed \(\eps>0\), the least error among separated completions
followed by the prescribed tensor is \(n^{7/3+o(1)}\).
This is a factor of \(n^{4/3+o(1)}\) above \(16n\). The truncations
are about a factor of \(n\) above the threshold. At the threshold
itself, the peak bound rules out repair of a matching square by
single flips that never increase the error. In the order \(32\)
example, every repair must change both rows of at least one
matched pair.

\subsection*{Notation and estimates}
We use \(AX=XB\). Write \(d(X,Y)\)
for the number of entries in which the two matrices differ, with
labels and signs fixed. Write \(D(X)=\dH(X)\) for the least
distance when a Hadamard target exists. Equivalence of matrices
allows independent signed permutations of rows and columns.
Transposition is an additional operation. A flip negates one
entry. A rectangle reversal negates the entries on \(R\times C\)
for sets of rows \(R\) and columns \(C\).

A signed perfect matching is a symmetric matrix supported on the
ordered pairs of a partition into disjoint pairs, with one sign on
each pair. We call \(X\) a matching square when both defects are
four times signed perfect matchings. Its error is \(16n\). A parity
class on either axis consists of lines with the same parity of the
number of negative entries. A minority is a class of smaller size,
where an absent class has size zero. We say an axis has mixed
parity when both classes are present.

We use the flip formula and the two bounds for distance to any
Hadamard target \(H\) from
\cite[Lemma 3.1 and Theorem 4.2]{Farrell}. For a flip at \((i,c)\)
and \(d=d(X,H)\) these are
\begin{align}
 \Delta E&=8\bigl(n-1-X_{ic}(AX)_{ic}\bigr), \label{eq:flip}\\
 8d(n-d)&\le E(X)\le 8d(n+d-2). \label{eq:edit}
\end{align}
We also use Henriksson's support bound
\cite[Lemma 3.1 and Corollary 3.2]{Hen}.

\section{The threshold and single flips}\label{sec:threshold}

\begin{theorem}[Formal]\label{th:boundary}
Let \(4\mid n\), \(n\ge12\), and let \(X\) be a sign matrix of order
\(n\) with \(E(X)=16n\). Exactly one of the following holds.
\begin{enumerate}
\item Some row or column pair has dot product \(2\bmod 4\).
There is a unique Hadamard matrix within two entries of \(X\), and
it is at distance two.
\item Both defects are four times signed perfect matchings.
Every Hadamard matrix of order \(n\) differs from \(X\) in at least
\(n\) entries. Every rectangle reversal has error at least \(E(X)\).
\end{enumerate}
\end{theorem}

\begin{proof}
Two lines on the same axis have dot product \(2\bmod 4\) exactly
when their parities differ. If one of the classes has size \(k\),
the ordered cross pairs give
\begin{equation}
 E(X)\ge8k(n-k),\qquad E(X)\equiv8k(n-k)\pmod {32}.
 \label{eq:budget}
\end{equation}
Indeed the squares of the cross dots are \(4\bmod 16\), and the
squares of the within-class dots are \(0\bmod 16\). At \(E=16n\)
the smaller \(k\) must be even, and \(k\ge4\) would cost at least
\(32(n-4)>16n\). Thus each minority has size zero or two.

For the mixed case, transpose if needed so the rows have a minority
\(\{i,k\}\). Each cross dot has magnitude two, and there is one
within-class unordered pair of magnitude four, since the excess
over \(16(n-2)\) is 32. For row \(i\), put \(w=A_{ik}\) and
\(y_c=X_{ic}(AX)_{ic}/4\). These are integers. The diagonal entries
of \(A(XX\tr)\) and \(A(XX\tr)A\) give
\[
 \sum_c y_c=n-2+w^2/4,\qquad
 \sum_c y_c^2\ \ge\
 \begin{cases}
 n(n-2)/4-2 & w=0,\\
 n(n-2)/4+n-2(n-2) & |w|=4.
 \end{cases}
\]
The cubic terms come from triangles containing \(i\). For \(w=0\)
there is at most one such triangle, with contribution at least
\(-32\) in \(A^3\). For \(|w|=4\), equality in the lower bound
requires \(A_{k\ell}=-(w/4)A_{i\ell}\) for every majority row \(\ell\).

Suppose all scores \(y_c\) in the minority rows are at most
\(M=n/4-1\). If \(B\) has all entries divisible by four, \(AX=XB\)
and \(4|b|\le b^2\) for such entries give
\(\sum_c|y_c|\le n\). The first moment forces \(w=0\) and total
negative magnitude at most one. Then \(\sum_c y_c^2\le Mn\),
contrary to the second moment. If the columns are mixed, let
\(T\) be their minority and \(F\) the endpoints of their extra
edge when it is in the majority. Outside \(T\) the absolute scores
are at most one, or two on \(F\). Modulo two, outside \(T\) the
score is odd precisely when \(X_{ic}X_{kc}\) has a fixed sign.
On \(T\) the condition reverses. This follows by reducing
\((AX)_{ic}\) modulo eight, using \(2s X_{\ell c}\equiv
2s-4[ X_{\ell c}=-1]\pmod 8\) for \(s=\pm1\).
If \(a\) scores on \(T\) are odd, at most \(n/2+|w|/2-2+a\)
outside it are odd. If there are \(b\) such odd scores, the sum
and sum of squares outside \(T\) are at most \(b+2|F|\) and
\(b+4|F|\). The first moment gives a nonnegative sum on \(T\),
so both scores there have magnitude at most \(M\).
The resulting upper bounds for the total second moment are
\(2M^2+n/2+8\) if \(w=0\) and \(2M^2+n/2+10\) if \(|w|=4\).
The lower bounds exceed them by \(n^2/8-12\) and \(n^2/8-n-8\),
respectively, positive in the required orders except at
\(n=12,\ |w|=4\).

In that case the sum on \(T\) is at most \(4-a\) and the sum
outside is at most \(6+a+2|F|\). The first moment is 14, forcing
equality and \(|F|=2\). The second moment is at least 22 and at
most \(22-2a\). Thus \(a=0\), and the scores on \(T\cup F\) are
two on both minority rows. All other scores are nonnegative by
the equality in the sum bound. In each of the eight columns
where \(X_{ic}X_{kc}=w/4\), the equality in the cubic bound
makes the sum of the two scores equal to two. These columns are
disjoint from \(T\cup F\). The two first moments would then sum
to at least \(16+16=32\), exceeding 28.
Therefore a flip with score \(4y_c\ge n\) exists. By
\eqref{eq:flip} its error is strictly below \(16n\) and is
\(24\bmod 32\). The strict threshold gives a one-entry repair
there. Inequality \eqref{eq:edit} excludes distance zero or one
at the starting error, and separation of Hadamard matrices
\cite[Corollary 4.3]{Farrell} gives uniqueness.

Now suppose all dots on both axes are divisible by four. If
there are \(a\) active rows and \(b\) active columns, meaning
nonzero rows of \(A\) and \(B\), the support bound gives
\(E\ge16na/b\) and, by transposition, \(E\ge16nb/a\).
Equality implies \(a=b\), every active degree is \(s=n/a\)
on either axis, and every nonzero dot has magnitude four.

Let \(C\) be the active columns, \(M_C=X[:,C]X[:,C]\tr\), and
\(W=M_C-A\). The inactive columns are orthogonal, so
\(W^2=nW\), \(W_{ii}=a\), and \(WA=nA\). If \(A_{ij}\ne0\),
the sum of the squares of \(A_{ij}W_{j\ell}-a A_{i\ell}\)
is zero, by these identities and \(as=n\). Thus the support of
row \(j\) of \(W\) is the neighborhood of \(i\) in the row
defect. Two neighborhoods that meet are equal. For adjacent
\(i,j\) we have \((M_C)_{ij}=A_{ij}\). Rows sharing a neighbor
agree up to sign on \(C\), and a pair with neither an edge nor
a common neighbor has \((M_C)_{ij}=0\). The column calculation
also partitions \(C\) into neighborhoods of size \(s\) on which
the product of any two active rows is constant.

For active rows \(i,j,k\), sum \(1+xy+xz+yz\) over \(C\) for
their three signs \(x,y,z\). Each summand is zero or four, so
\[
 4s\mid a+(M_C)_{ij}+(M_C)_{ik}+(M_C)_{jk}.
\]
Repeating a row gives \(2s\mid a+(M_C)_{ij}\). Fix an edge
\(ij\). If \(a=2s\), then \(2s\mid4\) and \(n\le8\).
Otherwise there is a row \(k\) outside the two disjoint
neighborhoods of \(i,j\). Then \(2s\mid a\). If \(a\le4s\)
this gives \(a=4s\). If \(a>4s\), choose a neighbor \(\ell\)
of \(k\) and a row outside the neighborhoods of \(i,j,k,\ell\).
Together with \(i,k\) it gives three zero off-diagonal entries
of \(M_C\), so \(4s\mid a\). In either case the triple \(i,j,k\)
now gives \(4s\mid4\), hence \(s=1\). Both matchings follow.
Each paired row dot needs at least two edits to cancel, and the
pairs are disjoint. The rectangle assertion is the matching
inequality of \cite[Section 6]{Farrell}.
\end{proof}

The skew family of \cite[Theorem 1.3]{Farrell} attains the matching
branch at its orders \(4q\). Its exhibited target is at distance \(n\),
and every target is at least that far away. The negative of the
exhibited target is at distance \(n^2-n\). At order eight, Mark's
rectangle example \cite[Proposition 2.4]{Mark} has error \(128\),
homogeneous defects on both axes, and distance four. Section~\ref{sec:census}
records the certified examples at this order.

\begin{lemma}[Formal]\label{le:radial}
Let \(X,Y\) be sign squares of order \(n\). If \(X\) is a
matching square and \(k=d(X,Y)\), then
\[
 E(Y)\ge16n+8k(n-4-k).
\]
\end{lemma}
\begin{proof}
Put \(L=(Y-X)/2\), \(U=LX\tr\), \(V=LY\tr\), and \(T=LL\tr\).
The change in the row Gram is
\(M=2(U+U\tr)+4T\), and \(V=U+2T\). Entrywise,
\[
 M_{ij}^2=4U_{ij}^2+4U_{ji}^2+8(V_{ij}V_{ji}-2T_{ij}^2).
\]
If \(k_i\) entries change in row \(i\), the last parenthesis is
a sum of \(k_i k_j\) signs. In the product \(V_{ij}V_{ji}\)
the terms from pairs of columns edited in both rows sum to
\(T_{ij}^2\). Subtracting twice that square reverses those signs.
Thus \(\norm{M}_F^2\ge8\norm{U}_F^2-8k^2\). We have
\(\norm{U}_F^2=nk+\ip{L}{LB}_F\) and
\(2\ip{A}{M}_F=8\ip{L}{AX+AL}_F\), with the Frobenius pairing.
Using \(AX=XB\) gives
\[
 E(Y)-E(X)\ge8k(n-k)+4\ip{L}{AY+YB}_F .
\]
Each entry of \(AY\) and of \(YB\) has magnitude four. There
are \(k\) nonzero entries of \(L\), of magnitude one.
This bounds the last term below by \(-32k\).
\end{proof}

\begin{theorem}[Formal]\label{th:peak}
Let \(4\mid n\), \(n\ge12\), and let \(X\) be a matching sign
square of order \(n\). Every finite path of single flips from
\(X\) to any Hadamard matrix reaches error at least \(2n^2+32\),
including paths that revisit entries. If \(H\) is a Hadamard matrix
with \(d(X,H)=n\), some path of \(n\) flips from \(X\) to \(H\)
has peak exactly \(2n^2+32\). On this path the square at step
\(n-2\) is at distance \(n-2\) from \(X\) and has error \(16(n-2)\).
Every sign square of error strictly below \(16n\) is at least
\(n-2\) edits from \(X\).
\end{theorem}
\begin{proof}
Each target is at distance at least \(n\) by the row matching.
Distance from \(X\) changes by one at a step, so every path
crosses the distance \(n/2-2\), when Lemma~\ref{le:radial} gives
the claimed peak lower bound. If the error of \(Y\) is below
\(16n\), either \(Y\) is a target or it lies within two edits of
one by \cite[Theorem 1.1]{Farrell}. This gives the last assertion
by the triangle inequality and uses only the row matching.

For a target at distance \(n\), each matched pair on each axis
has exactly two edits. The edit counts on each axis have a
common parity because all old and new dots are divisible by four.
If on an axis all counts are odd, each line changes once.
Otherwise, in each pair one line is untouched and the other
changes twice. Suppose both axes have the latter property.
Put \(m=n/2\) and choose a changed column \(b\) with edits in
rows \(i,j\). Let \(a,c\) be the other edited columns of \(i,j\).
On the \(m\) untouched rows, a signing of column \(a\) agrees
with \(b\) except at the mate of \(i\). This follows by comparing
the original dot with row \(i\) and its zero dot after the two
edits. The same holds for \(c\) with the mate of \(j\). These
exceptions differ, and \(a\ne c\), since the two signed columns
agree on the other untouched rows and disagree at the exceptions.
The sum of the three signed columns of \(H\) has squared norm
\(3n\). On the untouched rows alone it has squared norm
\(9(m-2)+2>3n\) for \(m\ge6\). This rules out even counts on
both axes.

Transpose if necessary so each column changes once. Take \(k\)
columns from \(H\) and keep the others as in \(X\). Two columns
from \(H\) are orthogonal, a mixed pair has dot of magnitude two,
and two kept columns contribute only if matched. If \(p\) pairs
are wholly kept, the error is \(8k(n-k)+32p\).
Take one column from each pair before taking their mates. For
\(k\le n/2\), \(p=n/2-k\), so the error equals the bound of
Lemma~\ref{le:radial}. For \(k\ge n/2\) it is \(8k(n-k)\).
The first part peaks at \(k=n/2-2\) and the second part is
bounded by \(2n^2\). At \(k=n-2\) the error is \(16(n-2)\).
The path is shortest since each step changes just one entry.
\end{proof}

The attained peak applies to the skew family with \(n\ge12\).
Banica's different family \cite[Theorem 8.1]{Stuck} gives a
quadratic rise in error between constant multiples of \(n^2\).
Here the peak has an exact value whenever the matching admits
an \(n\)-edit repair.

\section{The next levels}\label{sec:levels}

Call the Gram test positive if \(E<16n\), or if \(E=16n\) and at
least one axis has mixed parity.

\begin{theorem}[Formal]\label{th:interval}
Let \(X\) be a sign square with \(4\mid n\) and \(n\ge12\).
\begin{enumerate}
\item The Gram test is positive precisely when some Hadamard
matrix has distance at most two from \(X\).
\item If \(E(X)>16n\), then \(\dH(X)=3\) precisely when a single
flip gives a positive test. Here the equality asserts attainment.
\item If \(16n<E(X)<32(n-4)\), then every Hadamard target
either is at distance three, in which case
\[
 E(X)=L_j:=24(n-3)+32j,\qquad j\in\{0,1,2,3\},
\]
or is at distance at least \(n-3\). If no flip gives a positive
test, the lower bound is \(n-2\) for \(E(X)\equiv0\bmod32\)
and \(n-3\) otherwise.
\item Given any Hadamard matrix \(H\) of order \(n\), the four
\(L_j\) are exactly the energies of sign squares \(X\) with
\(d(X,H)=\dH(X)=3\), before restricting the energy to the interval.
\end{enumerate}
\end{theorem}

\begin{proof}
The strict threshold, its zero case, and Theorem~\ref{th:boundary}
prove sufficiency of the Gram test. Inequality \eqref{eq:edit}
puts any input within two entries at or below \(16n\), where the
matching alternative excludes a target that close. Flipping
towards a target at distance three passes the test. A successful
flip gives a target within three by the triangle inequality, and
\(E>16n\) excludes smaller distances.

Inequality \eqref{eq:edit} excludes \(4\le d\le n-4\) in the
open interval. The parity of \(d\) is the parity of the total
number of negative entries of \(X\), since a Hadamard target at
these orders has even total. The size of either parity class
has the same parity. Thus \eqref{eq:budget} gives \(E\equiv0\)
for even \(d\), and \(E\equiv24\) for odd \(d\), modulo 32.
At distance three, \eqref{eq:edit} and this residue give the
four values. The even residue also gives the stronger
lower bound on the far distance.

For attainment choose three distinct rows \(i,j,k\) of \(H\).
Flip \((i,p),(j,q),(k,r)\) in three distinct columns. If \(a,b,c\)
are the three rectangle products for pairs of flipped positions
in \(H\), the resulting error is \(24(n-1)+16(a+b+c)\) by
\eqref{eq:flip}. Each pair of prescribed relative signs on the
three rows occurs \(n/4\) times. This follows by summing
\((1+uH_iH_j)(1+vH_iH_k)\) entrywise for \(u,v\in\{\pm1\}\).
At \(p\) prescribe the \(ij\) and \(ik\) products to be positive.
At \(q\) prescribe \(ji=a\) and \(jk=1\), and at \(r\) prescribe
\(ki=b\) and \(kj=c\). The counts permit distinct columns and
give any three signs. The resulting energies all exceed \(16n\),
so the three edits are minimal. The strict upper endpoint
retains \(j=0,1\) at order 12, \(j=0,1,2\) at order 16, and
all four from order 20.
\end{proof}

\begin{proposition}[Formal]\label{pr:adjacent}
Let \(X\) be a sign square of order \(n>4\) whose row defect
is four times a signed perfect matching, with \(E(X)=16n\).
Suppose a Hadamard matrix \(H\) satisfies \(d(X,H)=n\).
There are single flips at \(X\) giving respectively
\[
 (E,\dH)=(24n-40,n-1),\qquad (24n+24,n+1).
\]
In particular these pairs occur next to the skew family of
\cite[Theorem 1.3]{Farrell} for every skew Hadamard factor
of order \(q\ge2\), with \(n=4q\).
\end{proposition}
\begin{proof}
The score \(X_{ic}(AX)_{ic}\) is \(4\) or \(-4\), and the
scores of any row sum to 16. A negative score exists since
\(n>4\). Flipping there increases the magnitude of one matched
dot from four to six, so the disjoint pairs require at least
\(n+1\) edits. Returning through \(X\) attains that distance.
Every flip towards \(H\) therefore has score four and gives
distance \(n-1\) by the triangle inequality in both directions.
The energy values follow from \eqref{eq:flip}.
\end{proof}

\begin{proposition}[Formal]\label{pr:three}
Let \(4\mid n\), \(n>12\), and let \(X\) be a sign square with
\(E(X)=24(n-3)\). If its two parity minorities \(R,C\) both
have size three, a flip in \(R\times C\) gives error \(16(n-2)\)
and \(\dH(X)=3\).
\end{proposition}
\begin{proof}
Equality in \eqref{eq:budget} gives zero within each part of
either defect and magnitude two across the cut. Let \(R=\{i,j,k\}\).
Choose \(p,q\notin C\) with relative products \(ij,ik\) both
positive at \(p\) and both negative at \(q\). Each pattern
occurs \(n/4>3\) times by orthogonality. For \(\ell\notin R\),
use \(AX=XB\) at \((\ell,p),(\ell,q)\), multiplying by
\(X_{ip},X_{iq}\) respectively and adding. This gives
\[
 2A_{i\ell}=\sum_{c\in C} X_{\ell c}(B_{cp} X_{ip}+B_{cq}X_{iq}).
\]
Each coefficient is zero or has magnitude four, so one or
three are nonzero. If all three are nonzero, the same pattern
count on the columns of \(C\) allows a row outside \(R\)
making all three terms agree in sign. The magnitude twelve
contradicts the left side. Thus the vector \(A_{i\ell}\) over
the majority rows is twice a single column \(c\in C\), up to sign.

With \(m=n-3\), all scores \(X_{ib}(AX)_{ib}\) have magnitude
at most \(2m\), and the score at \(c\) has this magnitude.
The sum of the scores is \(4m\). Exactly half lies on \(C\),
by expanding \(X_{ib}(XB)_{ib}\) and pairing the two ends of
every cross term. If the score at \(c\) is negative, the other
two scores on \(C\) are both \(2m\). In either case
\eqref{eq:flip} gives a flip to \(16(n-2)\), and
Theorem~\ref{th:interval} then gives the distance.
\end{proof}

\subsection{A cut at the upper endpoint}
A positive cut on an axis is a defect equal to \(+2\) across a
set of four labels and its complement, and zero within either part.
For \(n=4+4q\) with \(q\ge2\) even, a positive Hall defect means
positive cuts on both axes.

\begin{theorem}[Formal]\label{th:hall-form}
Let \(X\) be a sign square of order \(n=4+4q\), with \(q\ge2\)
even, and fix four rows \(R\) and four columns \(C\).
It has the positive cuts at \(R,C\) exactly when, up to relabelling
within the parts and a global sign, it is obtained from a Hadamard
matrix in Orrick's form \cite[Section 3.5, equations (3.3) and
(3.4)]{Orrick} by the following replacement. Put \(P=J_4-2I_4\)
and keep the large square \(D_0\), with its four row and column
fields of size \(q\). Replace the corner by \(P\) and the upper
and lower wing templates in field \(j\) by column \(j\) and row
\(j\) of \(P\), respectively. In this case both defects have
rank two and \(E(X)=32(n-4)\).
\end{theorem}
\begin{proof}
In Orrick's display the corner is \(-P\), the upper wing
templates \(w_j\) are orthogonal of squared norm four, and
the lower wing templates are \(s_jw_j\) with \(s=(1,-1,-1,-1)\).
The block of \(D_0\) between two fields has row and column sums
two in matching fields and zero otherwise. Replacing the
templates leaves the same-part dots unchanged. The mixed dot
of small row \(i\) and a large row in field \(j\) becomes
\((PP\tr)_{ij}+2P_{ij}=2\). The same holds on the column axis.

Conversely write \(X\) in the four blocks on \(R,C\) and their
complements. Equating blocks in \(AX=XB\) gives a common row
and column sum \(a\) for the corner and the large square. Each
column of the upper wing and each row of the lower wing has
sum \(b\), and each row of the upper wing and column of the
lower wing has sum \(qb\). The dot of the sum of the small
rows and the sum of the large rows is \(32q\) by the cuts,
and \(8qab\) by the block sums. Thus \(ab=4\). Since the
short sums \(a,b\) are even, a global sign makes both two.

Each short line now has one negative entry. Order the corner
columns to make the corner \(P\). Each column of the upper wing
and row of the lower wing has one negative entry specifying its
field. The long wing sums \(2q\) give size \(q\) for each
field. For a large row in field \(j\), let \(v\) be its four
field sums in \(D_0\). Its mixed dots give \(Pv+4e_j=2\mathbf1\).
Since \(P^2=4I\), \(v=2e_j\). Transpose for the column sums.
Restoring Orrick's templates and corner preserves the same-part
dots and cancels each mixed dot, since \((-P)s_jw_j=-2w_j\).
The restored sign matrix is Hadamard. Each defect is a nonzero
cut with two independent indicator columns. Counting its entries
gives the error.
\end{proof}

\begin{theorem}[Formal, with certified computations at orders 12 and 20]\label{th:hall-distance}
Let \(X\) have a positive Hall defect, possibly after independent
signed permutations on the two axes, so \(n=4+4q\) with \(q\ge2\)
even. There is a Hadamard target at distance \(n+2\). The nearest
distance is 10 at \(n=12\), 22 at \(n=20\), and one of \(n,n+2\)
at \(n>20\).
\end{theorem}
\begin{proof}
Use the positive form of Theorem~\ref{th:hall-form}. Write
\(m=n-4\) and \(Q\) for the \(4\times4\) sign matrix with negative
row masks \(0,6,12,10\), with bit zero in column zero. Replace
the lower wing by the rows of \(Q\) in the same fields and the
corner by \(V\), obtained from \(Q\) by negating column zero.
The upper wing and \(D_0\) stay in place. Both new short
matrices have row Gram \(4I\), and \(VQ\tr=-2P\). The mixed
dots therefore vanish. Each large row changes once and the
corner changes six times, giving \(m+6\) edits.

For any target \(H\), let \(d=d(X,H)\) and let \(k_i\) be the
number of edits in row \(i\). Each of the row and column cuts
must be covered by changed lines. A repair in at most four edits
would therefore change each small row and column once in the
corner. Every edited column would have to be constant on the
large rows to remove its changed row's mixed dots. Two such
columns could not be orthogonal: they would agree or disagree in
all \(m>4\) large rows. Thus \(d>4\), and \eqref{eq:edit}
gives \((d-4)(m-d)\le0\), so \(d\ge m\). The edit counts have
one parity on one part and the opposite parity on the other.
Both parts are even, so \(d\) is even.

For every edit \((i,c)\), expanding \(HB=n(X-H)+H(X-H)\tr X\)
gives
\begin{equation}
  2(n-d)\le X_{ic}(HB)_{ic}\le X_{ic}(XB)_{ic}+4k_i .
  \label{eq:halledit}
\end{equation}
The first inequality bounds the sum of \(d\) signed terms
of magnitude two. The score on the right before \(4k_i\) is
\(mX_{ic}\) in the corner and \(4X_{ic}\) elsewhere.
If \(d=m\), flipping any differing entry and applying
\eqref{eq:edit} at distance \(m-1\) shows its score is at
most eight. In a row of at most two edits, \eqref{eq:halledit}
forces all edited signs to be positive. Since \(B\) is
nonnegative, \(X_{ic}(HB)_{ic}\) at those edits is at most the
score. Hence every edited large row costs at least three.
The odd counts must be on the four small rows. If \(m>8\)
an edited small row needs a corner edit, since otherwise
\(B\) vanishes among all its edited columns and the score there
is at most four. The corner score must be \(-m\). The required
\(8\le -m+4k_i\) on each small row exceeds the total budget.
If \(m=8\), either all four small rows cost at least three each,
or a small row changes once. Its column has at least two of
the eight large rows of the wrong sign to cancel their mixed dots.
Their edits cost at least six in addition to the four small rows.
This also excludes \(d=m\).

Suppose \(d=n-2\). Write \(u_i,v_i\) for the sums in row \(i\)
of \(H\) on \(C\) and its complement. The first inequality in
\eqref{eq:halledit} says \(X_{ic}u_i\ge2\) for an edit outside
\(C\), and \(X_{ic}v_i\ge2\) for one in \(C\). If equality
holds, every term in that inequality is tight. In particular
\begin{equation}
 X_{ic}H_{ib}X_{jb}X_{jc}=-1
 \quad\text{for every edit }(j,b).
 \label{eq:hallequality}
\end{equation}
The short sums \(u_i\) are \(0,\pm2,\pm4\). The number of zeros
is three times the number of sums of absolute value four, since
\(\sum_i u_i^2=4n\). These statements also hold for columns.

If the large rows were odd, at most two edits would lie on small
rows. There could be at most two zero short column sums, so all
short column sums would have magnitude two. Any changed short
column segment would require two positive entries to change
by the common sign condition from \eqref{eq:halledit}. Those
two small rows would have positive even counts, exceeding the
budget of two. With the small rows untouched, a large row
cannot change once since every column has both signs on the
small rows. The budget fails again. Thus the odd rows and odd
columns are precisely \(R,C\).

If neither axis has a zero short sum, every short sum has
magnitude two. Any large column with edits on \(R\) must have
two positive edits there. The corresponding rows have \(u_i=2\),
hence no edits on \(C\). Equation \eqref{eq:hallequality} at
the two edits, using an edit in each column of \(C\), makes
the two corner rows equal. This contradicts the corner \(P\).
If there are no such edits, the four small rows have even
counts, because edits on short parts with sums of magnitude two
come in pairs. So one axis has a zero short sum. Transpose to
make it a row sum. Each zero short sum gives a singleton
positive edit in \(C\), and there are exactly three such rows,
all in \(R\). The three singleton edits must use one column.
Otherwise two distinct columns of \(C\) would agree on every
unchanged large row, more than \(m/2\) such rows, whereas the
two columns are orthogonal with at least two agreements on \(R\).
The common column's sum on \(R\) becomes \(-4\). The transpose
argument now gives the same short-sum pattern on both axes,
\(0,0,0,-4\) on the four small lines. There are no wing edits,
since each would need a pair on a short part with at most one
available position. The corner costs six. If \(b\) edits remain
in the large square, they change positive signs and
\(\sum_i u_i v_i=4m-4b-2m=0\), so \(b=m/2\). The budget
\(m+2=6+m/2\) forces \(m=8\).

At \(m=8\) one can attain ten edits by making the first row
and first column of \(P\) all negative and negating the first
diagonal field block of \(D_0\), which is all positive at this
order. The corner Gram stays \(4I\). The large row dots
are unchanged by the zero cross-field sums, and the altered
corner cancels the mixed dots with the new field sums.

At \(n=20\) the remaining distance to exclude is \(20\).
The certified check uses the multiset of row profiles
\((k_i,u_i^2,v_i^2,u_iv_i)\), whose sum must be \((20,80,320,0)\).
An unchanged large row contributes \((0,4,4,4)\).
If \(x=2-u_i\) and \(y=b_i-v_i\), with \(b_i=8\) on \(R\)
and \(2\) elsewhere, then
\[
 |x|+|y|\le2k_i,\quad x+y\equiv2k_i\pmod4,\quad
 xv_i\ge0,\quad yu_i\ge0.
\]
When both sums are nonzero the first inequality is an equality,
by \eqref{eq:halledit}. With at most six changed large rows,
a singleton small row has \(u_i=0\) and needs at least four
changed large rows, because its edited column must have
constant sign on all unchanged large rows. A double edit in
a large row requires exactly six changed large rows and has
\(u_i=2\). Indeed the edited columns must agree or disagree
on every unchanged large row. Their prescribed dot and their
nonnegative dot on \(R\) force disagreement and both columns
in the same part. Two small columns cannot supply their
required total sum of 16 on the large rows from at most six
changed rows. This proves the double-edit restriction.

The profile enumeration first excludes odd large rows and
then excludes seven or eight changed large rows. With six,
the double-edit restriction and the check exclude such
profiles, and five changed large rows would need a double
edit. With four changed large rows all four need at least
four edits each. The check with that restriction leaves at
most three changed large rows. The singleton restriction then
forces at least three edits in each small row, leaving at most
two changed large rows. Apply the same conclusion to columns,
so each row has at most two edits outside \(C\).
In the last check \(|y|\le4\), \(k_i\le6\), and if \(v_i\ne0\),
then \(2k_i\le |x|+4\) by the common sign of edits in \(C\).
This excludes zero, one and two changed large rows. Each check
enumerates the admissible multisets with repetitions and tests
the required total.
\end{proof}

\begin{theorem}[Formal]\label{th:one-cut}
Let \(X\) be a sign square of order \(n=4+4q\), \(q\ge2\).
Suppose signing rows gives a positive row cut on \(R\).
Then \(E(X)=32(n-4)\), and exactly one of the following holds.
\begin{enumerate}
\item A reversal on \(R\) in one column repairs \(X\), and \(\dH(X)=4\).
\item \(q\) is odd, a reversal on \(R\) and a set of \(q\) columns
repairs \(X\), and \(\dH(X)=n-4\).
\item \(q\) is even, and after also signing columns \(X\) has a
positive Hall defect with row cut \(R\). It comes from the
replacement in Theorem~\ref{th:hall-form}. The distance is ten
at \(n=12\) and lies in \(\{n,n+2\}\) for \(n\ge20\), with
the exact value at 20 in Theorem~\ref{th:hall-distance}.
\end{enumerate}
A positive row cut has rational rank two and \(R\) is a parity
class. Conversely, if \(E(X)=32(n-4)\), the row defect has
rational rank two, and a parity class has size four on either
axis, then a signing gives a positive cut on at least one axis.
\end{theorem}
\begin{proof}
Work with positive row dots across the cut and write \(m=4q\).
Let \(r,v\) be the indicator vectors of \(R\) and its complement
and put \(a=X\tr r,\ b=X\tr v\). With
\(s=(b-a)/(q-1)\), \(\ell=a-s\), direct multiplication gives
\[
 Xs=4\mathbf1,\quad X\ell=mr+4v,\quad
 \norm{s}^2=16,\quad \norm{\ell}^2=4m,\quad
 2B=s\ell\tr+\ell s\tr.
\]
For the last identity one can use \(AX=XB\) and invertibility
of \(X\), since the two exceptional eigenvalues of \(XX\tr\)
are \(n\pm4\sqrt m>0\). The zero diagonal of \(B\) separates
the supports of \(s,\ell\). Each nonzero entry equals the
corresponding short sum \(a_j\). Column signs make them two
or four. If \(s\) has a single four, its column is constant by
\(Xs=4\mathbf1\). Reversing on \(R\) there repairs, and
covering the row cut costs at least four.

Otherwise \(s\) has four twos. For a column on its support
and one off its support, the respective full column sums
are \(2(q+1)\) and \(2\ell_j\), and their dot is \(\ell_j\).
The dot is congruent modulo four to the sum of their column
sums. Thus \(\ell_j\equiv 2(q+1)\pmod4\) off the support of
\(s\). If \(q\) is even all these \(\ell_j\) are two, giving
the second positive cut. If \(q\) is odd the nonzero
\(\ell_j\) are four, at \(q\) positions. On these columns
the small rows are positive and each large row sums to one
by \(X\ell=mr+4v\). Reversing the indicated rectangle cancels
all mixed row dots. A four-edit repair would need a column
constant on the large rows, since every small row would edit
once. The possible full large-row sums \(b_j\) are
\(2q,4,0\), all smaller than \(m\) in magnitude. Thus \(d>4\),
and \eqref{eq:edit} forces \(d\ge m\).
Undoing the signings transports the repairs with their costs.

The positive cut has two independent indicator columns,
and the cross dots distinguish the parity classes. For the
converse on the row axis, \eqref{eq:budget} is tight for the
class of size four. Its cross block has entries \(\pm2\)
and all other entries of the defect vanish. The rank of the
defect is twice the rank of the cross block. Rank one of
that block permits signing it to be positive. The column
axis follows by transposition. The two defects have equal
rank because \(X\) and \(X\tr/n\) induce inverse maps on
their kernels in the appropriate directions.
\end{proof}

The rectangle case uses the repair criterion of
\cite[Section 5, Theorem 3]{Trades}. Mark's rank two
quantization \cite[Theorem 2.1]{Mark} gives \(E=8a(n-a)\)
for some integer \(a\) with \(1\le a\le n/2\).
A cut of size four gives \(a=4\). The classification here
uses the cut itself and gives the nearest distances under
that hypothesis.

\subsection{Small orders}\label{sec:census}

\begin{proposition}[Certified computation in Lean]\label{pr:hall-count}
At order 12 there is one equivalence class admitting the two
positive Hall cuts. In the normalized display with its four
fixed fields, the orientation check retains 128 of the 4096
choices for the off-diagonal field blocks.
At order 20 there are at least seven equivalence classes
admitting the two positive Hall cuts. Under the hypothesis
\texttt{Marked.Classified}, there are exactly seven.
This hypothesis says that every Hadamard matrix of order 20
is equivalent to one of the three specific Hadamard bases
\texttt{Marked.H} in the audit.
\end{proposition}

At order 12 the diagonal field blocks of the large square are
all positive. Each off-diagonal block has row and column sums
zero, so there are two orientations. The check compares the
retained forms under row and column swaps within fields and
transports arbitrary positive cuts to these labels. At order 20
the lower count checks seven representatives and excludes all
equivalences between them. For the upper count, apply the
\(n+2\) repair and mark the four small rows \(R\) and column
zero \(k\) of the repaired corner. Products on \(R\) recover
the corner columns as those with the same product as column
\(k\). For an outside column \(j\), the quantity
\[
 H_{ik}H_{ij}\sum_{\ell\in R}H_{\ell k}H_{\ell j}
\]
recovers twice the original entry in the small rows and minus
twice the entry in the large rows, in the repaired labels.
The corner and lower wing then follow from the field sums.
Thus a mark determines at most one class. On each supplied base
the check covers 1140 eligible marks by signed automorphisms
from three, three and one starting marks, respectively.
Hall's classification, reported in \cite[Section 6]{Orrick},
gives the three Hadamard classes. Coverage by the specific
bases is the named hypothesis. The distance 22 in
Theorem~\ref{th:hall-distance} is independent of it.

\begin{proposition}[Certified computation in Lean]\label{pr:finite-levels}
At order eight, sign squares of error 128 occur at each of
the nearest distances two, four and eight. In the open interval
\(16n<E<32(n-4)\), there are examples with
\((n,E,\dH)=(12,216,9),(12,248,11)\) and two certified inputs
at \((16,344,15)\). The input at \((12,216,9)\) has parity
minorities of size three on both axes, and every flip strictly
increases its error.
\end{proposition}

The certified checks use the displayed matrices and their witnesses,
the recognition test, and matching lower bounds. A separate external
enumeration in C++ and Python covers \(0\le E\le32(n-4)\) at
orders \(8,12,16,20\). It finds 56604 classes under signed
permutations of the two axes. In the open interval it finds only
the listed three-edit energies and four classes farther than
three. To enumerate, generate the majority rows before the
minority rows under the remaining budget from \eqref{eq:budget}.
A reverse deletion order taking a row of greatest incident
cost within its part gives the necessary prefix tests. Signed
equivalence of prefixes is tested by a colored graph with two
vertices for the signs of each line. An exact target search
checks the nearest distance of each retained class. The
\levelsfile{census/README.md}{enumeration files} give the
algorithm, counts and reproduction commands. The exhaustive
claim belongs to this external computation.

\section{Completion of a matching transversal}\label{sec:transversal}
Let \(n=4q\) with \(q\ge2\), and let \(X\) be a matching sign
square. A transversal selects one row of each matched pair.
The selected rows are mutually orthogonal. A completion is
a Hadamard matrix agreeing with these rows at their original
labels. For a partial extension the added sign rows must be
mutually orthogonal and perpendicular to the same selection.

\begin{theorem}[Formal]\label{th:lines}
Every such \(X\) is equivalent to
\begin{equation}
 \begin{pmatrix}V+U&V-U\\ V-U&V+U\end{pmatrix},
 \qquad UU\tr=aI,\quad VV\tr=bI,\qquad a=q-1,\quad b=q+1 ,
 \label{eq:pair}
\end{equation}
where \(U,V\) are complementary ternary squares of order \(2q\).
At each position exactly one of \(U,V\) has a nonzero entry,
which is a sign. Conversely any such pair yields the two matching
defects. In these labels a fixed transversal has rows
\([\,V+SU\ \ V-SU\,]\) with \(S\) diagonal of signs. Set
\(W=SU\) and \(T=-W\tr V\). Its available sign lines, identifying
a sign row with its negative, are in bijection with pairs
\(\{c,-c\}\) of vectors \(c\in\mathbb Z^{2q}\) satisfying
\begin{equation}
 a\mid Tc\ \text{entrywise},\qquad c\tr c=a,\qquad
 [\,c+e\ \ c-e\,]\ \text{has uniform parity},\quad e=Tc/a .
 \label{eq:unit}
\end{equation}
Every pair of distinct lines is orthogonal. The number of
lines is the maximum number of rows that can be added.
A full extension exists if and only if there are \(2q\) lines.
In that event the added rows are unique up to signs and order.
The assertions transport to the original labels of the selected rows.
\end{theorem}
\begin{proof}
Sign each matched pair positively on both axes and place the
two members in opposite halves. The equation \(AX=XB\)
gives identical diagonal blocks and identical off-diagonal
blocks. Their half-sum and half-difference give \(V,U\).
The diagonal and off-diagonal blocks of the new row Gram
are \(2(VV\tr+UU\tr)\) and \(2(VV\tr-UU\tr)\).
This gives the two weights. Conversely the two block Gram
calculations give the matching defects, since square factors
with positive weight also have scalar column Grams.

Write a possible added row as \([\,c+e\ \ c-e\,]\), taking
half-sums and differences. Orthogonality is equivalent to
\(Vc=-We\), or \(ae=Tc\). For two such solutions \(c,e\)
and \(x,y\) the balance identity is
\[
 b\,c\tr x=a\,e\tr y.
\]
The dot of the joined vectors is \(2(c\tr x+e\tr y)\).
For a sign addition, squared norm \(4q\) and balance give
\(c\tr c=a\) and \(e\tr e=b\). Conversely a unit in
\eqref{eq:unit} has joined norm squared \(4q\).
If the joined entries are odd this makes them all signs.
If \(q\) is odd and the joined entries \(z_i\) are even,
take a retained row \(r\). The congruence \(z_i^2\equiv
2r_i z_i\bmod8\) and orthogonality give \(8\mid4q\), a
contradiction. If \(q\) is even, \(a\) is odd and
\(W(c+e)=(W-V)c\) is odd entrywise, because \(W-V\) is
a sign square and \(c\tr c=a\) is odd. Each column of \(W\)
has odd weight \(a\), so \(a(c+e)=W\tr W(c+e)\) is odd
entrywise as well. Both halves are then odd.

For two joined vectors passing the parity condition, subtract
a retained row from each odd vector to make it even.
Their original dot is divisible by four by orthogonality to
that row and its squared length \(4q\). Thus \(c\tr x+e\tr y=2k\)
for some integer \(k\), and balance gives
\(q\,c\tr x=a k\). It follows that \(a\mid c\tr x\).
Distinct unit lines have \(|c\tr x|<a\), so their dot is zero.
Each line can be used once and all can be used together.
A full extension exhausts the lines, and undoing the
normalizing permutations and signs returns the chosen rows
to their original entries.
\end{proof}

\begin{proposition}[Formal]\label{pr:lattice}
For a pair and fixed transversal as in Theorem~\ref{th:lines},
if \(q\) is even then
\[
 \Lambda=\{c\in\mathbb Z^{2q}: a\mid Tc\ \text{entrywise}\},
 \qquad (c,x)_\Lambda=c\tr x/a
\]
is an integral self-dual lattice. Every unit gives a sign
addition. The fixed transversal completes exactly when
\(\Lambda\) is isometric to the ordinary integer lattice.
For any \(q\ge2\), if diagonal sign matrices \(S,F\) satisfy
\(SVU=UVF\), then the transversal for \(S\) completes.
In particular the all-positive choice of \(S\) works when
\(U\) and \(V\) commute.
\end{proposition}
\begin{proof}
The congruence lattice contains \(a\mathbb Z^{2q}\).
At even \(q\), balance and \(\gcd(a,b)=1\) give integrality.
Pairing a real dual vector with \(a e_i\) forces its coordinates
to be integers. Since \(TT\tr=abI\), the vectors \(T\tr e_i\)
also belong to \(\Lambda\), and pairing with them forces
\(a\mid Tc\). Thus the dual equals \(\Lambda\). The oddness
argument in Theorem~\ref{th:lines} makes the unit parity
condition automatic. A full set of orthogonal units gives an
isometry onto the lattice, since its Gram is the identity
in the scaled product and the coordinates of all lattice
vectors in this basis are integral. Conversely such an
isometry supplies the units.

For the sufficient condition use the rows of \(U\tr\) for \(c\)
and the corresponding rows of \(-F V\tr\) for \(e\).
The vectors are complementary and the displayed matrix
equation is precisely \(Vc=-SUe\) for each row.
Their scaled products give the full number of additions.
\end{proof}

At even \(q\) the survival test for a unit \(c\) when the sign
choice changes on a set of rows with projection \(P_I\) is
\(W\tr P_I Vc\equiv0\bmod a\). The change in \(ae\) is twice
this vector, with \(a\) odd. For one changed row \(i\), the
test is \((Vc)_i\in\{0,a,-a\}\), using the weight of \(c\).
When the changed rows of \(W\) are independent modulo every
prime dividing \(a\), reduction and division by those primes
give equivalence to the separate tests. Orthogonality and odd
row weight give separate support positions for any two rows.
For three rows and primes at least five, a putative dependence
with nonzero first coefficient forces the other two coefficients
to equal it up to signs, by testing separate support positions.
The signed sum would then be zero over the integers, since its
entries have magnitude at most three. Thus the independence
condition holds for two rows, and for three if \(3\nmid a\).
These are formal tests in \levelsfile{MoveAudit.lean}{the move audit}.

\begin{proposition}[Formal]\label{pr:ternary}
If \(q\) is odd and \(r\) is an integer with \(3\nmid r\),
there is no integer matrix \(M\) of order \(2q\) with
\(MM\tr=3rI\). In particular no sign square has both matching
defects at order 20 or 28.
\end{proposition}
\begin{proof}
Reduce \(M\) modulo three to \(N\), and put
\(Q(x)=\sum_i x_i^2\) over \(\mathbb F_3\).
The image of \(N\tr\) consists of isotropic vectors. If \(Nx=0\),
lift \(x\) to an integer vector \(z\) with \(Mz=3v\).
As \(r\ne0\), \(M\tr M=3rI\), so \(r z\tr z=3v\tr v\) and
\(Q(x)=0\). Set \(f(0)=2,\ f(1)=f(2)=-1\).
Summing \(f(u^2+v^2+t)\) over \(u,v\in\mathbb F_3\) gives
\(-3f(t)\), hence \(\sum_x f(Q(x))=2(-3)^q<0\).
Sum \(f(Q(x)+2y\tr Nx)\) over \(x,y\).
For fixed \(y\) translation by \(N\tr y\) gives the same
negative sum. For fixed \(x\) the sum over \(y\) vanishes
if \(Nx\ne0\), and otherwise every term is two. This is
impossible. At order 20 use \(V\) of weight six in
\eqref{eq:pair}. At order 28 use \(U\) of weight six.
\end{proof}

\begin{theorem}[Certified computation in Lean]\label{th:first}
Among orders \(n\ge8\) divisible by four, the least order of a
matching sign square with no completing transversal is 32.
There is one matching class at each of orders \(8,12,16\)
under independent signed permutations, and every pairwise
orthogonal selection of rows extends at those orders.
Every matching square at order 24 has a completing choice.
The explicit inputs \(X_{32}\) and \(X_{36}\) defined in the
audit have no completing choice. Their maxima over transversal
choices are eight and ten added rows, respectively.
\end{theorem}
\begin{proof}
For the two explicit inputs use the normal form
\eqref{eq:pair}. Their coefficients and extension rows are
given in the \levelsfile{completion/certificate/README.md}{order 32 data}
and \levelsfile{completion/odd/README.md}{order 36 data}.
In each case, if a vector \(w\) has \(|c\tr w|\ge a\) for
every possible added unit \(c\), Bessel's inequality bounds
the number of added rows by \(\norm{w}^2/a\).

At order 32 use an odd vector \(w\in\Lambda\) of squared
norm 56. The product \(c\tr w\) is odd and divisible by
\(a=7\). Each certificate record specifies such a \(w\)
and a restricted sign choice on the support of \(Vw\bmod7\).
It imposes \(U\tr S Vw=0\bmod7\). The same test holds for
any signs outside that support, and for a common reversal
of the signs on the support. The checked cover supplies a
vector for every \(S\).

At order 36 the records give a vector \(e\) with
\(t_0=U\tr e\) divisible by \(a=8\) entrywise and
\(\sum_i(t_0)_i\equiv8\bmod16\). Take \(w\) congruent to
\(t_0-V\tr Se\) modulo 16, with squared norm at most 80.
For an addition \([\,c+z\ \ c-z\,]\),
\(Vc=-SUz\) gives \(c\tr w\equiv(c+z)\tr t_0\equiv8\bmod16\).
Here the support of \(e\bmod8\) gives the sign pattern
to be covered. This cover is also checked for all \(S\).
The two norm bounds give eight and ten, and the explicit
extension rows attain them for masks 464 and 21402 in the
paired labels, using a set bit for the second row of a pair.

For the smaller orders the proof covers the supports of the
two complementary factors and their orthogonal signings.
The reduction checks row and column permutations along the
prefix search and transfers completing choices to the original
labels. At orders \(8,12,16\) the checks give a single class
and check every choice on its representative. An orthogonal
selection contains at most one row from each pair and can be
enlarged to a transversal. At order 24 the certified signings
reach a checked list of 74 packed pairs, each supplied with a
completing choice. Proposition~\ref{pr:ternary} excludes order
20 and order 28.
\end{proof}

The least order refers to failure for every choice on one input.
The external
\levelsfile{completion/wide/README.md}{mask counts}
already find failing choices at order 24 on each of the listed
inputs. For both certified counterexamples, the largest partial
extension has \(n-8\) rows in total. This reaches the general
ceiling from Verheiden's seven-row completion theorem, as quoted
in \cite[Section 1]{Kline} and \cite[following Theorem 1]{Diakin}.

Completion of fixed rows and shortest repair measure different
constraints. The external study records 800000 and 800015 at
order 32 both have distance bounds from 38 to 96. The mask counts
give 68 completing choices on the first and zero on the second.
See the \href{\repobase/hadamard/near-miss/results/algebraic.csv}{distance bounds}
and \levelsfile{completion/search/blocks.csv}{mask data}.
Record 800015 is an input in the
\href{\repobase/hadamard/near-miss/results/runs.csv.gz}{near-miss study records}.
Its array uses the circulant construction of
\cite[Section 9, Theorem 9.1]{Stuck}. The certificate for
\(X_{32}\) uses a signed relabelling of that input. The
normalized pair has positive matching edges. The stored array
has negative edges on both axes before the sign changes.

\begin{theorem}[Formal]\label{th:trans-tensor}
Let \(n=4q\), \(q\ge2\), and let \(X\) be a matching sign square.
Fix a transversal \(R\) with \(k\) perpendicular sign lines.
For any Hadamard matrix \(Q\) of positive order \(t\), the
maximum number of mutually orthogonal sign rows perpendicular
to \(Q\otimes R\) is \(tk\). For \(X_{32}\) and \(X_{36}\)
the corresponding maxima over choices of this single repeated
transversal are \(8t\) and \(10t\), respectively.
\end{theorem}
\begin{proof}
Write an added row in \(t\) blocks \(z_1,\ldots,z_t\) of length
\(n\). For every retained row \(r\) the orthogonality conditions
are \(Q(\ip{r}{z_1},\ldots,\ip{r}{z_t})\tr=0\), so each
block is on an available sign line. This is the slice argument
of Bulutoglu and Kaziska given in \cite[Section 5]{Kline}.
The span of these lines in all \(t\) blocks has dimension
\(tk\), bounding the size of any orthogonal family. Tensoring
\(Q\) with one row from each of the \(k\) mutually orthogonal
lines attains it. The maxima over choices follow from
Theorem~\ref{th:first}. Both tensor examples remain short
by \(8t\) rows.
\end{proof}

\section{Repair after tensoring}\label{sec:tensor}
For a sign square \(X\) of an order admitting a Hadamard
matrix, let \(\dst(X)\) be the infimum of
\(\dH(Q\otimes X)/t^2\) over Hadamard factors \(Q\) of
positive order \(t\). Let \(F(X)\) be the minimum expected
distance from \(X\) among laws of sign squares \(Y\) of its order
satisfying
\begin{equation}
 \mathbb E(YY\tr)=\mathbb E(Y\tr Y)=nI .
 \label{eq:law}
\end{equation}
The latter definition makes sense at every positive order, since
independent fair signs give feasible means.

\begin{theorem}[Formal]\label{th:relax}
Let \(X\) be a sign square of positive order \(n\) and suppose
a Hadamard matrix of order \(n\) exists. Then
\(F(X)\le\dst(X)\le D(X)\). The real minimum in the definition
of \(F\) is attained at a rational vertex, and is the infimum of
costs of rational laws with finite support.
For any factor \(Q\) and any Hadamard repair \(H\) of
\(Q\otimes X\), the normalized cost of \(H\) is attained at
some factor of order \(ut\) whenever a Hadamard matrix of
order \(u\) is supplied.
\end{theorem}
\begin{proof}
Write \(H_{pq}\) for a block of size \(n\times n\) of \(H\).
Remove the outer sign by setting \(Y_{pq}=Q_{pq} H_{pq}\).
In a fixed block row \(\sum_q Y_{pq}Y_{pq}\tr=tnI\)
from \(HH\tr=tnI\), and likewise the column Gram sums in a
fixed block column equal \(tnI\). A uniform block gives a law
satisfying \eqref{eq:law}. Its expected cost is the full edit
count divided by \(t^2\), since the outer signs preserve all
disagreements in a block. The upper inequality follows by the
order-one factor.

Combine repeated outcomes to get probabilities on the finite
set of sign squares. The feasible set is a compact rational
polytope and contains a point mass at a Hadamard target.
The objective is rational linear and has a minimum at a vertex,
which is rational since its independent active equations
have rational coefficients.

For persistence, tensor the input and repair with the same
Hadamard matrix of order \(u\) and regroup the indices. Both
the edit count and the square of the factor order multiply
by \(u^2\). The energy scaling for a sign square \(Z\) is
\begin{equation}
 E(Q\otimes Z)=t^3 E(Z),\qquad
 d(Q\otimes X,Q\otimes Z)=t^2 d(X,Z).
 \label{eq:scales}
\end{equation}
Indeed the tensor row Gram has \(t\) copies of the row Gram of
\(Z\), each multiplied by \(t\). This energy identity is also
the constant-layer case of \cite[Theorem 7.1]{Mark}.
\end{proof}

A pointwise inequality for every sign outcome \(Y\),
\[
 \alpha+\ip{C_1}{YY\tr}_F+\ip{C_2}{Y\tr Y}_F\le d(X,Y),
\]
gives the lower bound \(\alpha+n\operatorname{tr}(C_1)
+n\operatorname{tr}(C_2)\) on \(F(X)\) by averaging. The
coefficient matrices can be symmetrized because both Grams are
symmetric. This is the weak dual bound for the finite
linear program.

\begin{proposition}[Formal with certified matrices]\label{pr:mark}
For Mark's order-eight input \(M\) of
\cite[Proposition 7.1]{Farrell}, \(F(M)=\dst(M)=D(M)=7\).
Every Hadamard factor of positive order \(t\) has
\(\dH(Q\otimes M)=7t^2\).
\end{proposition}
\begin{proof}
Use the disjoint column pairs \((0,2),(1,5),(3,7),(4,6)\)
in the fixed input. Their dot products are \(-4,4,-4,-2\).
Twice the number of edits in a pair bounds the change of its
dot product in the signed direction of its original value.
Average over a feasible law. The mean of each repaired dot is
zero, so the expected cost is at least \((4+4+4+2)/2=7\).
The repair in \cite[Proposition 7.1]{Farrell}, from Mark's
construction \cite[Theorem 7.3]{Mark}, attains seven. Tensor
that repair for the upper bound at each factor.
\end{proof}

\begin{theorem}[Formal with certified witnesses]\label{th:ones}
For the all-ones square \(J\) of order eight,
\[
 D(J)=22,\qquad F(J)=\dst(J)=64/3 .
\]
A specified Hadamard factor of order 12 has a repair at
distance 3072, saving 96 entries over separate repairs.
For each supplied Hadamard matrix of order \(u\) there is
a factor of order \(12u\) attaining the normalized cost \(64/3\).
\end{theorem}
\begin{proof}
A column sum \(s\) of an order-eight sign square is even,
so \((s-2)(s-4)\ge0\). The mean sum of squared column
sums is 64 by the row Gram constraint. Summing and averaging
the inequality gives mean total sign sum at most \(64/3\),
or expected distance at least \(64/3\). At base order,
integrality rounds up to 22. In the Walsh square of order
eight negate column zero and then all rows other than row
zero. The new row sums are \(6,2,\ldots,2\), giving distance 22.

Let \(A_0,A_1\) be the circulant sign squares on
\(\mathbb Z/8\mathbb Z\) with negative first-row positions
\(\{0,4\}\), \(\{0,1,3\}\), respectively. Their costs are
16 and 24. Aside from shift zero, the autocorrelations of
\(A_0\) and \(A_1\) vanish except at shift four, where they
are \(8,-4\), respectively. Thus the law with weights
\(1/3,2/3\) attains \(64/3\) and has both mean Grams as in
\eqref{eq:law}. Also \(A_0 A_1\tr=A_1 A_0\tr\).
For example, \(A_0\) is symmetric and the sums of the
coefficients of \(A_1\) on pairs of positions four apart
are symmetric modulo four.

To arrange the two tiles, use the Goethals-Seidel array of
\cite[Theorem 9.1]{Stuck}, with the reversal \(i\mapsto-i\)
modulo three, on the four words
\[
 (x,y,y),\qquad(-x,y,y),\qquad(-y,x,y),\qquad(-y,x,y).
\]
Their cyclic correlations sum to zero at shifts one and two,
and to \(4x^2+8y^2\) at shift zero. In shift one the first
two words contribute \(2y^2\), and the last two contribute
\(-2y^2\). Write the resulting array as \(xS_0+yS_1\).
The two coefficient matrices have disjoint supports,
\(S_0 S_0\tr=4I,\ S_1 S_1\tr=8I\), and
\(S_0 S_1\tr+S_1 S_0\tr=0\). Hence \(Q=S_0+S_1\)
is Hadamard. The two mixed identities cancel cross terms
in the row Gram of
\[
 H=S_0\otimes A_0+S_1\otimes A_1.
\]
The unmixed Gram is \(I_{12}\otimes(4A_0A_0\tr+8A_1A_1\tr)
=96I\), so \(H\) is a Hadamard matrix. Removing the outer
signs gives 48 blocks of cost 16 and 96 of cost 24.
Thus \(d(Q\otimes J,H)=3072\), which attains the fractional
lower bound. Separate repairs cost \(144\cdot22=3168\).
Persistence is Theorem~\ref{th:relax}.
\end{proof}

The \tensorfile{verify_witness.py}{witness data} also specify an
independent repair using four words on
\(\mathbb Z/3\mathbb Z\times\mathbb F_2^3\).
Its correlations, outer factor, tile counts and cost are
certified in Lean.
\begin{proposition}[Formal]\label{pr:sm-factors}
For \(J\) as above, no factor of order a power of two attains
\(64/3\). At order two the separate cost \(88\) is minimal.
If a sign factor of order four and a Hadamard repair give
a cost below \(352\), the total sign sum of the blocks after
removing the factor signs is \(324,328,332\) or \(336\).
For every real law satisfying \eqref{eq:law} at order eight,
if its cost for \(J\) is at most \(64/3+\eta\), the probability
of any row or column sum outside \(\{2,4\}\) is at most \(3\eta\).
\end{proposition}
\begin{proof}
The integer \(64t^2/3\) would be required for exact attainment,
which excludes the powers of two. At order two or four,
apply the column-sum inequality in a block row with \(t\)
tiles. The block Gram equation bounds its total corrected
sign sum by \(64t/3\). The sign sum is a multiple of four,
since the eight full rows have the same parity of negative
counts and de-signing a block of width eight preserves parity.
This rounds the bound to 40 per block row at \(t=2\) and
84 at \(t=4\). The former gives \(88\) edits. At \(t=4\)
a strict gain requires a total above \(320\) and at most \(336\).
For the probability bound, the expected sum of
\((s-2)(s-4)\) over all columns is 12 times the excess cost,
and the row calculation gives the same identity. Each offending
line contributes at least eight to one of the sums.
\end{proof}

Diakin's fractional completions \cite[Theorem 2 and Section 6]{Diakin}
and \cite[Part I, Section 2, Scope]{Hidden} also
distinguish fractionally feasible Grams from simultaneous
orthogonality for prescribed rows. Here both Grams are averaged
over entire squares and the infimum concerns joint repairs as
the factor varies.

\section{Gram error of explicit sign squares}\label{sec:explicit}
A sign completion appends sign rows to a prescribed array to make
a square. The appended rows may have nonzero inner products.
Truncation of a larger Hadamard matrix gives one construction when
no rows are prescribed. There is a different estimate for a sign
completion that keeps the two-block array of
\cite[Sections 3 to 5]{Kline}.

\begin{proposition}[Formal]\label{pr:corner}
Let \(X\) be an integer square of order \(n\), \(B_0\) a sign
matrix of size \(n\times r\), and \(C_0\) a sign square of
order \(r\). Suppose the distinct row dots of \(X\) and \(B_0\)
sum to zero and \(B_0\tr B_0+C_0\tr C_0=(n+r)I\).
These conditions hold when
\(\left(\begin{smallmatrix}X&B_0\\ *&C_0\end{smallmatrix}\right)\)
is Hadamard. With \(E\) counting ordered off-diagonal squares,
\[
 E(X)=nr(n-r)+E(C_0),\qquad
 \sum_{j\ne i}\ip{X_i}{X_j}^2=nr-\norm{C_0(B_0)_i\tr}^2 .
\]
The contribution from each row is between \(nr-r^3\) and \(nr\).
If that row has \(k_i\) nonorthogonal partners then
\(k_i r^2\ge nr-r^3\).
\end{proposition}
\begin{proof}
Each off-diagonal entry of \(XX\tr\) is the negative of the
corresponding entry of \(B_0B_0\tr\). Likewise the off-diagonal
entries of \(C_0\tr C_0\) and \(B_0\tr B_0\) are negatives.
The equality \(\norm{B_0B_0\tr}_F^2=\norm{B_0\tr B_0}_F^2\)
gives \(E(X)+nr^2=E(C_0)+rn^2\). For one row \(i\),
apply \(B_0\tr B_0+C_0\tr C_0=(n+r)I\) to \((B_0)_i\tr\)
and take the dot with that vector. Removing the diagonal
term \(r^2\) gives the formula. The \(r\) entries of
\(C_0(B_0)_i\tr\) have absolute value at most \(r\).
Each nonzero off-diagonal row dot also has absolute value
at most \(r\), giving the partner bound.
\end{proof}

\begin{theorem}[Formal]\label{th:trunc}
For every \(\eps>0\), all sufficiently large orders \(n\)
admit a sign square with \(E(X)\le n^2(\log n)^\eps\).
For every \(\eps,\delta>0\) and all sufficiently large \(n\),
one can truncate a Hadamard matrix of order \(n+r\) with
\(0<r\le(\log n)^\eps\) so every retained row and column
contributes between \((1-\delta)nr\) and \(nr\) and has at
least \(n/r-r\) nonorthogonal partners.
\end{theorem}
\begin{proof}
Kolpakov \cite[Corollary 2]{Kolpakov} bounds the positive gap
\(r\) using base-two logarithms. Changing the base introduces
a constant, which is absorbed by using a smaller exponent and
increasing the threshold on \(n\). This gives
\(r\le(\log n)^\eps\) with natural logarithms.
In the Lean proof the gap is obtained from
the smooth-summand theorem of the after-Young port and the
packet argument of that corollary. Proposition~\ref{pr:corner}
and its transpose give the estimates, since \(r^2/n\) tends
to zero. Summing the upper row bound gives \(E\le n^2r\).
\end{proof}

\subsection{Finite two-block arrays}
Write \(w=th+d\), \(d=s_0+s_1\). The \(th\) prescribed rows
are
\begin{equation}
 G=[\,S\mid P_0\otimes v_0\mid P_1\otimes v_1\,],
 \qquad GG\tr=wI .
 \label{eq:seed}
\end{equation}
The finite block data consist of an integer \(th\times th\)
core \(S\), two orthogonal length-\(t\) sign columns \(v_j\),
and integer \(h\times s_j\) matrices \(P_j\) with
\(P_jP_j\tr=s_j I\), such that \(G\) is a sign array.
There are integer \(h\times h\) matrices \(T_j\) and positive
integers \(\mu_j\) with
\begin{equation}
 S(a\otimes v_j)=(2T_j a)\otimes v_j,\qquad
 T_jT_j\tr=\mu_j I,\qquad \lambda_j=4\mu_j .
 \label{eq:modes}
\end{equation}
The underlying blocks come from Young \cite[Sections 2 and 6]{Young}.
In Kline's coordinates the two directions are constant on
each of two equal halves of a block \cite[Sections 2 and 5]{Kline}. A core of the form
\(a_0\otimes v_0+a_1\otimes v_1\) is a sign core if each
block has one coefficient in \(\{\pm1\}\) and the other zero.
Call an appended row separated if one coefficient vector is
zero, with sign tails arbitrary. Different rows may choose
different directions.

\begin{lemma}[Formal]\label{le:rows}
For the block data \eqref{eq:seed} and \eqref{eq:modes}, let \(z\)
be a column consisting of a core with the indicated coefficient
condition and sign tails \(y_j\) of lengths \(s_j\). Then
\[
 \norm{Gz}^2=t\sum_j \norm{2T_j a_j+P_j y_j}^2
 \le2t\sum_j(\lambda_j\norm{a_j}^2+s_j^2).
\]
If \(z\) is separated and
\(10\lambda_j h\ge h^2+12s_j^2\) for both \(j\), then
\(\norm{Gz}^2\ge th^2/60\).
\end{lemma}
\begin{proof}
The actions and the orthogonality of \(v_0,v_1\) give the
identity. The two norm estimates for each mode are
\(\norm{2T_j a_j}^2=\lambda_j\norm{a_j}^2\) and
\(\norm{P_j y_j}^2\le s_j^2\), the latter by Bessel.
For the occupied direction of a separated row put \(u=2T_j a_j\)
and \(v=P_j y_j\). The inequality \(\norm{5u+6v}^2\ge0\)
gives \(30\norm{u+v}^2\ge5\norm{u}^2-6\norm{v}^2\ge h^2/2\).
\end{proof}

\begin{proposition}[Formal]\label{pr:finite-completion}
For the block data \eqref{eq:seed} and \eqref{eq:modes},
assume the finite size conditions
\begin{equation}
 \begin{gathered}
 d=2h+r,\quad 0\le r\le h,\quad rt^2\le w,\quad
 e\ge0,\quad e^2\le w,\\
 h\le s_j,\qquad \lambda_j=w-ts_j .
 \end{gathered}
 \label{eq:sizes}
\end{equation}
If there are Hadamard matrices of orders \(h\) and \(d+e\),
there is a separated sign completion \(X\) with
\(t^2E(X)\le44w^3\).
If \(t\ge3\) and the two gap inequalities of Lemma~\ref{le:rows}
hold, every separated sign completion satisfies
\(120t^2E(X)\ge w^3\).
If a Hadamard matrix of order \(2h\) is supplied in place
of the one of order \(h\), the upper bound also holds for
the mixed construction below, for every permutation of its
\(2h\) columns and every choice of \(r\) distinct rows.
\end{proposition}
\begin{proof}
Take the rows of an order-\(h\) Hadamard matrix in the first
direction and then in the second direction. Repeat \(r\) of
the distinct cores in the first bank, each once. Take the
combined tails to be the leading \(d\times d\) truncation of a
Hadamard matrix of order \(d+e\). For the array \(Z\) of new
rows,
\begin{equation}
 E(X)=2\sum_{z\text{ a row of }Z}\norm{Gz\tr}^2
             +\sum_{i\ne j}\ip{Z_i}{Z_j}^2 .
 \label{eq:sum-split}
\end{equation}
Here the sum over rows counts their labels. When \(t=0\) the
cores are empty and the scaled upper bound is immediate.
For \(t>0\) the upper bound in Lemma~\ref{le:rows} is at most
\(8w^2/t\), using \(ts_j\le w\), \(\lambda_j\le d\) and
\(\sum_j\norm{a_j}^2=h\). The first term is at most
\(16dw^2/t\le32w^3/t^2\). Under the lower bound hypotheses,
each such row contributes at least \(th^2/60\ge w^2/(240t)\)
against the old rows. The first term is at least \(dth^2/30\),
which gives the desired lower bound since \(d\ge2h\) and
\(w\le2th\).

The core dot is \(th\) on exactly \(2r\) ordered pairs of new
rows and zero elsewhere. Each tail dot \(c_{ij}\) has magnitude
at most \(e\), by the deleted columns. Thus the second term
is bounded by \(4r(th)^2+2d^2e^2\le12w^3/t^2\).
A repeated pair contributes \((th+c_{ij})^2\). Other pairs
contribute \(c_{ij}^2\). The tail-only sum is \(de(d-e)\)
plus the error of the deleted corner by
Proposition~\ref{pr:corner}.

For the mixed construction use all rows of the supplied
order-\(2h\) Hadamard matrix for the first bank, interpreting
its \(2h\) columns as half-block coordinates. The resulting
cores form an orthogonal basis of the mode space. Use \(r\)
distinct rows of the same matrix after the column permutation
for the surplus half patterns. Surplus cores are mutually
orthogonal. Parseval gives a squared dot sum of \((th)^2\)
against the first bank for each surplus core. The two upper estimates in
\eqref{eq:sum-split} therefore still apply. In a normalized
order-\(2h\) matrix the all-ones row survives every column
permutation and, if chosen, has dot \(th\) with an all-ones
basis core. The Parseval estimate is on the sum of squares.
\end{proof}

For comparison, if the prescribed array consists of \(w-d\)
orthogonal sign rows of length \(w\), appending \(d\) independent
uniform sign rows gives expected error \(wd(2w-d-1)\).
Each ordered pair involving a new row contributes \(w\) in
expectation, and the old pairs contribute zero.

\subsection{Supplied widths and tensor factors}
Use \(\Phi_\eps(n)=n^{7/3}(\log n)^\eps\) for the error scale.
The parameter hypothesis \texttt{Parameters} at \(n,\eps\)
consists of \eqref{eq:seed}, \eqref{eq:modes}, \eqref{eq:sizes},
\(n=uw\), \(t\ge3\), maximality of \(G\), and Hadamard orders
\(u,h,d+e\). Maximality means that no additional sign row is
perpendicular to all the prescribed rows. There is also a
real \(N\ge0\) satisfying
\begin{align*}
 61N/64&\le h\le N,\qquad s_j\le 35N/32,\qquad
 \lambda_j\ge13N/8,\\
 16n^{2/3}&\le t^2(\log n)^\eps\le64n^{2/3}.
\end{align*}
These bounds imply the two gap inequalities.

\begin{theorem}[Formal]\label{th:supplied}
Let \(n>1\), let \(\eps\) be real, and suppose the displayed
\texttt{Parameters} are supplied. For each Hadamard factor \(Q\)
of order \(u\) there is a separated sign completion \(X\)
of the base \(G\) such that
\[
 \Phi_\eps(n)/7680\le E(Q\otimes X)\le 11\Phi_\eps(n)/4 .
\]
The lower bound holds for every separated sign completion of
the base with arbitrary sign tails, followed by the same tensor.
\end{theorem}
\begin{proof}
Use Proposition~\ref{pr:finite-completion} and the cube
scaling in \eqref{eq:scales}. The base \(w^3\) becomes \(n^3\)
and the bounds on \(t^2(\log n)^\eps\) give the constants.
\end{proof}

\begin{theorem}[Formal conditional on the supply]\label{th:all-orders}
Assume \texttt{KlineSmallBranch}, the two-range supply of
two-block data specified in Appendix~\ref{app:supply}.
For each \(\eps>0\), every sufficiently large multiple of four
\(n\) has a sign square of order \(n\) with
\(E\le11\Phi_\eps(n)/4\).
\end{theorem}
\begin{proof}
Use the common packet width \(W\) from
\cite[Lemma 5 and equation (2)]{Kolpakov}, as derived in Lean
from the packet construction. Write \(n=uw\) with \(u\) the
full power of two dividing \(n/4\). For \(u\ge8W\), \(n/32\)
is a positive multiple of \(W\) through \(n\), so tensor a
Hadamard matrix of that order with a Walsh matrix of order
32. This is the full-order branch of \cite[Section 7.1]{Kline}.

For \(u<8W\), use the supply with first-prime parameter
\(\eps/2\). It gives \(t=4P\) with
\(n^{1/3}(\log n)^{-\eps/2}\le P\le
2n^{1/3}(\log n)^{-\eps/2}\). With \(N=w/(t+2)\) and
\(\Delta=w/t^2\), the widths are between \(N\) and \(N+\Delta/4\).
Put \(z_j=s_j-N\). The width equation gives
\(h=N-(z_0+z_1)/t\) and \(r=(1+2/t)(z_0+z_1)\).
This gives the stated bounds on the sizes and on \(\lambda_j\).
The supplied block count \(h=2q_0K\) and the common packets
give the order \(h\), since \(W\mid K\) for large \(n\).
Round \(d\) up to a multiple \(d+e\) of \(W\). Then
\(e<W\), \(d+e\le n\), and \(e^2\le w\) eventually.
The Walsh factor has the required order \(u\). Maximality
follows from Kline's finite criterion, using the block
actions and parity conditions \cite[Section 5]{Kline}.
Theorem~\ref{th:supplied} gives the desired upper bound in
this branch.
\end{proof}

The small branch supplies abstract finite data. The identification
with the unmodified explicit arrays uses Kline's prime and
multiplicity choices and his maximality argument
\cite[Sections 3 to 5]{Kline}, and the two Gram formulas and
block count \cite[Section 2]{KlineSizes}. These source steps are
on paper. The separated lower bound concerns completing the base
array before taking its Walsh tensor. The large power of two
argument uses the full Hadamard order directly, and gives no
completion estimate for the modified arrays of
\cite[Section 7.1]{Kline}.

\subsection{Projection of tails and a surplus of cores}
For one mode, let \(P\) be real with \(PP\tr=sI\) for \(s>0\).
For a target \(v\) put \(\Pi=P\tr P/s\) and \(y_*=P\tr v/s\).
The formal identities
\[
 \norm{Py-v}^2=s\norm{\Pi y-y_*}^2,\qquad
 \norm{y_*}^2=\norm v^2/s
\]
follow by applying \(P\tr\) to the residual. The projection is
contractive, so nearest-sign rounding of \(y_*\) gives an upper
bound for the projected error. It can miss the minimum:
\(P=(1,1,1,1)\) and \(v=2\) give a constant target \(1/2\).
Rounding up gives residual 2, while three plus signs and one
minus sign give zero.

At \(v=-2T_j a_j\), the target norm squared is
\(\lambda_j\norm{a_j}^2/s_j\). At the above widths
\(\lambda_j/s_j=2-(t+2)z_j/(N+z_j)\).
When \(t\) grows, \(z_j/(\Delta/4)\) tends to one and
\(h/s_j\) tends to one, the ratio tends to \(7/4\).
If \(\norm{a_j}^2=h/2\), the ratio of the target squared
norm to \(s_j\) then tends to \(7/8\). The projected-distance
identity and rounding are in the
\klinefile{Completions/TailBounds.lean}{tail estimates},
and the target norm and limits are in
\klinefile{Completions/TailSpecialization.lean}{the width specialization}.

\begin{proposition}[Formal]\label{pr:surplus}
Take a supplied \texttt{KlineArray} at width \(w>0\) and
\(t\ge16\), as in Appendix~\ref{app:supply}, with
\(s_0\in[N,N+\Delta/4]\) and
\(s_1\in[N+\Delta/8,N+\Delta/4]\). Consider a sign square \(X\)
whose leading core is \(S\) from this data. Suppose the \(d\)
appended cores consist of a full orthogonal first bank of
\(2h\) sign cores in the two-mode space, and \(r=d-2h\)
surplus sign cores in that space. Then
\[
 w^3\le64t^2 E(X)
\]
for every choice of sign tails.
\end{proposition}
\begin{proof}
Use the orthonormal frame \(U_0\) with columns
\(e_i\otimes v_j/\sqrt{t}\) and put \(L=th\).
The Gram of \(S\) on columns is \(wI-U_0
\operatorname{diag}(ts_j)U_0\tr\), with each width repeated
\(h\) times, by the supplied Gram formula. The first bank
contributes \(LU_0 U_0\tr\). If the surplus cores are
\(M U_0\tr\), the principal core block of the column defect
is therefore
\[
 U_0(M\tr M-D_1)U_0\tr,\qquad
 D_1=\operatorname{diag}(t(s_j-h)).
\]
Its squared norm is \(\norm{M\tr M-D_1}_F^2\).
Since each surplus core has squared norm \(L\),
\(\norm{M\tr M}_F^2=\norm{MM\tr}_F^2\ge rL^2\).
The mixed trace is at most \(rLt\max_j(s_j-h)\).
With \(s_j\ge h\) and \(\max_j(s_j-h)\le r\), this gives
\(E(X)\ge rL^2(1-2r/h)\). The window conditions give
\(r\ge\Delta/8\), and substitution of
\(h=N-(z_0+z_1)/t\), \(r=(1+2/t)(z_0+z_1)\) gives
\(64t^2 rL^2(1-2r/h)\ge w^3\).
\end{proof}

There is a weaker lower bound on paper for arbitrary appended rows
of the unmodified base arrays. In Kline's parity calculation
\cite[Section 5]{Kline}, \(P_jy_j\bmod4\) is a constant even
residue and \(T_j\bmod2\) is invertible and fixes constants.
If both directions occur, the residual in each mode has at
least one entry of absolute value two or more. Thus
\(\norm{Gz}^2\ge8t\). If a single direction occupies all the
blocks, \(\sqrt{h\lambda_j}-s_j\ge N/8\) by the window
bounds, giving \(\norm{Gz}^2\ge tN^2/64\).
If a half is nonconstant, its squared distance to the constants
is at least two. The complement of the two-mode space has
core Gram \(wI\), so the response there costs at least \(2w\).
For \(h\ge4\) and \(N^2\ge512\) all three cases give
\(E(X)\ge16td\) after summing the old versus new row
contribution. With a Walsh factor of order \(u\), a row
reshaped as a \(w\times u\) sign matrix \(Z\) contributes
\(u\norm{GZ}_F^2\) against the old rows. There are \(ud\)
new rows, so this lower bound scales by \(u^3\) even for
arbitrary appended rows. The per-mode estimates used here
are checked in Lean, with the aggregate deduction on paper.

\section{Open questions}\label{sec:questions}
\begin{enumerate}
\item Can an energy other than the four \(L_j\) occur strictly
between \(16n\) and \(32(n-4)\)?
\item Does a positive Hall defect ever have distance \(n\) above
order 20, or is its distance always \(n+2\) there?
\item Does a matching square force a Hadamard matrix of its order
to exist even when every transversal fails?
\item At a matching square with \(D(X)>n\), can the least peak
error along a path of single flips exceed \(2n^2+32\)?
\item Can using different transversals in different outer block
rows restore completion for either of the two inputs of
Theorem~\ref{th:first}?
\item Is \(F(X)=\dst(X)\) whenever the latter cost is defined?
More specifically, for \(d(X,H)=k\le n/2\) with \(H\) Hadamard,
is the fractional cost exactly \(k\), giving tensor distance
\(t^2k\) at every Hadamard factor of order \(t\)? Are the
optimal law and tensor repair unique when \(k<n/2\)?
Is \(F(X)=n\) for every matching square,
even without a Hadamard target? If so, can the normalized tensor
cost of record 800015 approach 32 despite its external lower bound
38 on ordinary repair?
\item What is the least error attainable with arbitrary appended
rows for the unmodified arrays of \cite[Sections 3 to 5]{Kline},
including their Walsh tensors? With \(n=uw\), \(t=4P\) and
first-prime parameter \(\eps/2\), can one show, uniformly over
the arrays, a lower bound of order \(u^2nt^2\), hence at least of
order \(u^2n^{5/3}/(\log n)^\eps\)? What is attainable with
mixed cores at small surplus \(d-2h\)?
\item How much ordinary or normalized repair do the explicit
constructions require? For a truncation deleting \(r\) rows and
columns with \(1\le r\le n\), do the bounds
\[
 \frac{r(\sqrt n-\sqrt r)^2}{4}\le F(X)\le
 \frac{rn^2}{2(n+r)}
\]
hold, and can normalized repairs achieve the same order \(nr\)
when \(r=o(n)\)? For a sign square formed by putting new rows \(Z\)
below orthogonal rows \(G\), is
\(F(X)\ge\norm{ZG\tr}_F^2/(8n)\)?
In particular, can one obtain the lower bound
\(n^{4/3}(\log n)^\eps/122880\) for the normalized cost of the
separated completions at the scaled widths?
\item Can an explicit construction attain \(E=o(n^2)\) at every
sufficiently large multiple of four?
\end{enumerate}

\appendix
\section{The two-range supply}\label{app:supply}
The exact supply used in Theorem~\ref{th:all-orders} is the
proposition \texttt{Completions.KlineSmallBranch}. Let \(\log^* n\)
be the least \(i\ge0\) for which \(n\) is at most the \(i\)th term
of the tower beginning with 2 and sending \(a\) to \(2^a\).
For each nonnegative integer \(C\) set \(W(n)=2^{C3^{\log^* n}}\).
The supply assumes that for every \(n\) and \(1\le a\le n\) the
two-sided packet predicate \texttt{PacketAt} holds at length
\(a\) and exponent \(C3^{\log^* n}\), as defined in the
\href{\repobase/submitted-lean/hadamard-orders-after-young-v2/after-young/ButsonTowers/ShortIntervalTheorem.lean}{packet development}.
Whenever this packet assumption holds, the supply requires
the following for each \(\alpha>0\) and all sufficiently large
\(n\). For every \(n=2^v(4m)\) with \(m\) odd and \(2^v<8W(n)\),
put \(w=4m\), \(Y=n^{1/3}(\log n)^{-\alpha}\).
Each of the ranges \([Y,11Y/10]\) and \([19Y/10,2Y]\)
contains a prime \(P\equiv1\bmod4\) with the following data.

Set
\[
 t=4P,\quad N=w/(t+2),\quad \Delta=w/t^2,\quad
 g=2^{\lceil\sqrt{W(n)\log\log n}\rceil},\quad K=g^2 .
\]
There is a prime \(p\) with \(N<p\le N+\Delta/8\), and
nonnegative integers \(d_0,B_0,B_1,M,\xi,x_0,x_1,\rho\)
such that
\begin{align*}
 w&=4(32g^2M+d_0),\qquad g\mid B_1,\\
 p+1+(t-4)d_0+tB_0&=16g^2\xi,\\
 2x_0&\equiv \xi\pmod P,\qquad x_0+x_1\equiv4M\pmod P,\\
 \rho+tB_1&\equiv32g^2x_1\pmod{4tK}.
\end{align*}
The spacing satisfies \(4tK\le\Delta/8\).
There is a \texttt{KlineArray} at \((w,t,p+1,s_1,K)\)
for every integer \(s_1\in[N,N+\Delta/4]\) congruent to
\(\rho\bmod4tK\).

Here a \texttt{KlineArray} at \((w,t,s_0,s_1,K)\) means the
block data \eqref{eq:seed} and \eqref{eq:modes}, a nonnegative
integer \(q_0\) with \(h=2q_0K\), the width equation
\(w=th+s_0+s_1\), and \(\lambda_j=w-ts_j\).
It includes \(\det S\ne0\), commutation of \(S\) with
\(I_h\otimes v_jv_j\tr\) for each \(j\), and the column Gram
identity
\[
 S\tr S=wI-I_h\otimes\bigl(s_0v_0v_0\tr+s_1v_1v_1\tr\bigr).
\]
The residue conditions imply \(p\equiv3\bmod4\) and \(g\mid s_1\).
The lower bound on the spacing as a positive integer and its
upper bound \(\Delta/8\) imply \(p+1\le N+\Delta/4\),
and one may choose \(s_1\) in the upper half of its window.
The conditional hypothesis supplies one successful first prime
in each range. The multiplicities of successful primes and the
explicit Paley, Walsh and signed shift construction used by
\cite[Sections 3 to 5]{Kline} lie outside the predicate.

\section{Lean verification}\label{app:lean}
The three projects are at commit
\href{https://github.com/paf0186/math/tree/4639c1c1ab370a61d6800783bf4d81f86a7eaec1}{\texttt{4639c1c1ab370a61d6800783bf4d81f86a7eaec1}}
of \nolinkurl{github.com/paf0186/math}. Use Lean
\texttt{v4.38.0-rc2} and Mathlib at \texttt{3b556f8}.
The audits give 451 axiom reports across 36 files.
The only axioms reported are \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
A certified computation uses Lean to check finite data or
enumeration steps as part of a proof. The external energy census
and mask experiments use separate programs. The build instructions
and full scope ledger are in the
\levelsfile{LEAN-STATUS.md}{Lean inventory} and the three
project READMEs.

In the first table, names written with the prefix \texttt{Levels.}
use the root namespace \texttt{Levels}. The other names are
relative to \texttt{NearMiss.Levels}.
In the other tables all names are relative to
\texttt{TensorRepair} or \texttt{Completions}, respectively.
The audit files print the assertions or their axiom dependencies.

\newcommand{\dcl}[1]{\nolinkurl{#1}}
\newcommand{\laudit}[1]{\levelsfile{#1.lean}{\texttt{#1}}}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\small
\begin{longtable}{@{}P{.085\linewidth}P{.24\linewidth}P{.605\linewidth}@{}}
\toprule
Result & Levels audit & Declarations\\
\midrule
\endhead
\ref{th:boundary} & \laudit{BoundaryAudit}, \laudit{MixedAudit},
\laudit{HomogeneousAudit} &
\dcl{boundary}, \dcl{Levels.mixed_boundary}, \dcl{homogeneous_obstruction},
\dcl{Perfect.far}\\
\ref{le:radial} & \laudit{PeakAudit} &
\dcl{Peak.distance_lower}\\
\ref{th:peak} & \laudit{PeakAudit} &
\dcl{Peak.path_lower}, \dcl{Peak.improvement_lower}, \dcl{Peak.one_edit_axis},
\dcl{Peak.stage_energy}, \dcl{Peak.shortest_path_exact},
\dcl{Peak.nearest_improvement}\\
\ref{th:interval} & \laudit{BoundaryAudit}, \laudit{SpectrumAudit} &
\dcl{repairable_iff}, \dcl{recognize_three}, \dcl{no_repair},
\dcl{cut_budget}, \dcl{energy_mod}, \dcl{d_parity},
\dcl{open_interval}, \dcl{triple_spectrum}\\
\ref{pr:adjacent} & \laudit{SpectrumAudit} &
\dcl{adjacent}, \dcl{adjacent_family}\\
\ref{pr:three} & \laudit{ThreeAudit}, \laudit{CensusAudit} &
\dcl{ThreeCut.three_by_three}, \dcl{ThreeCut.pattern_count}, \dcl{ThreeCut.nonzero_count}\\
\ref{th:hall-form} & \laudit{HallAudit}, \laudit{HallCensusAudit} &
\dcl{Levels.Hall.positive_defect_iff_orrick}, \dcl{Levels.Hall.normal_form},
\dcl{Levels.Hall.energy}, \dcl{hall_rank}\\
\ref{th:hall-distance} & \laudit{DistanceAudit}, \laudit{LowerAudit},
\laudit{ExceptionAudit}, \laudit{TwelveAudit}, \laudit{TwentyAudit} &
\dcl{Levels.PositiveHallDefect.distance_upper},
\dcl{Levels.PositiveHallDefect.distance_lower},
\dcl{Tight.distance_options}, \dcl{Twelve.all_twelve},
\dcl{Twelve.hall_levels}, \dcl{Twenty.all_twenty},
\dcl{Twenty.signed_twenty}\\
\ref{th:one-cut} & \laudit{OneCutAudit} &
\dcl{OneCut.classify_signed}, \dcl{OneCut.Cut.rank_and_parity},
\dcl{OneCut.of_minority_four}, \dcl{OneCut.rank_transpose}\\
\ref{pr:hall-count} & \laudit{OrientationsAudit}, \laudit{HallCensusAudit} &
\dcl{HallCensus.Orientations.count}, \dcl{HallCensus.Orientations.one_orbit},
\dcl{HallCensus.seven_classes}, \dcl{HallCensus.Marked.exact_seven}\\
\ref{pr:finite-levels} & \laudit{CensusAudit}, \laudit{HomogeneousAudit} &
\dcl{Census.two}, \dcl{order_eight_boundary}, \dcl{Census.eight},
\dcl{Census.three_at_twelve}, \dcl{Census.eleven},
\dcl{Census.fifteenA}, \dcl{Census.fifteenB}\\
\ref{th:lines} & \laudit{NormalAudit}, \laudit{TransversalAudit},
\laudit{ParityAudit}, \laudit{SmallAudit} &
\dcl{Completion.normalize}, \dcl{Completion.Normal.transversal},
\dcl{Completion.Pair.both_perfect}, \dcl{Completion.Pair.refined_iff},
\dcl{Completion.Pair.orthogonal_additions},
\dcl{Completion.Pair.adds_iff_lines}, \dcl{Completion.Pair.lines_exhausted}\\
\ref{pr:lattice} & \laudit{CompletionAudit}, \laudit{MoveAudit} &
\dcl{Completion.Pair.integral}, \dcl{Completion.Pair.real_self_dual},
\dcl{Completion.Pair.unit_sign}, \dcl{Completion.Pair.standard_iff},
\dcl{Completion.Pair.by_ratios}, \dcl{Completion.Pair.commuting}\\
\ref{pr:ternary} & \laudit{TernaryAudit} &
\dcl{Completion.Ternary.obstruction}, \dcl{Completion.Ternary.no_twenty},
\dcl{Completion.Ternary.no_twenty_eight}\\
\ref{th:first} & \laudit{FirstAudit}, \laudit{PrefixAudit},
\laudit{SigningAudit}, \laudit{SmallAudit}, \laudit{FailureAudit}, \laudit{OddAudit} &
\dcl{Completion.Small.first_failure}, \dcl{Completion.Small.every_selection},
\dcl{Completion.Small.all_twenty_four},
\dcl{Completion.Small.Orbit.one8}, \dcl{Completion.Small.Orbit.one12},
\dcl{Completion.Small.Orbit.one16}, \dcl{Completion.Counterexample.failure},
\dcl{Completion.Odd.failure}\\
\ref{th:trans-tensor} & \laudit{TensorCountAudit} &
\dcl{Completion.Normal.tensorAdds_max},
\dcl{Completion.exists_normal_tensorAdds_max},
\dcl{Completion.Counterexample.tensorAdds_max},
\dcl{Completion.Odd.tensorAdds_max}\\
\bottomrule
\end{longtable}

\begin{longtable}{@{}P{.085\linewidth}P{.24\linewidth}P{.605\linewidth}@{}}
\toprule
Result & Tensor repair audit & Declarations\\
\midrule
\endhead
\ref{th:relax} & \tensorfile{Audit.lean}{\texttt{Audit}} &
\dcl{tile_rowGram}, \dcl{tile_columnGram}, \dcl{tile_law},
\dcl{tile_expectedDistance}, \dcl{relaxation_bounds}, \dcl{realLP_minimum},
\dcl{tensor_distance}, \dcl{tensor_cost_multiple}, \dcl{realLP_dual_lower}\\
\ref{pr:mark} & \tensorfile{Audit.lean}{\texttt{Audit}} &
\dcl{markDual_certificate}, \dcl{mark_costs}, \dcl{mark_tensor_minimum}\\
\ref{th:ones} & \tensorfile{Audit.lean}{\texttt{Audit}} &
\dcl{J8_attains_fractional}, \dcl{J8_mixed_hadamard}, \dcl{J8_mixed_distance},
\dcl{J8_tensor_repair_savings}, \dcl{J8_optimal_at_multiple_of_twelve},
\dcl{FourWords.hadamard}, \dcl{FourWords.cost}\\
\ref{pr:sm-factors} & \tensorfile{Audit.lean}{\texttt{Audit}} &
\dcl{J8_dyadic_no_attainment}, \dcl{J8_factor_two_lower},
\dcl{J8_factor_four_excess}, \dcl{J8_column_gap}, \dcl{J8_row_gap},
\dcl{J8_inequalityTile_probability}\\
\bottomrule
\end{longtable}

\begin{longtable}{@{}P{.085\linewidth}P{.24\linewidth}P{.605\linewidth}@{}}
\toprule
Result & Construction audit & Declarations\\
\midrule
\endhead
\ref{pr:corner} & \klinefile{Audit.lean}{\texttt{Audit}} &
\dcl{corner_error}, \dcl{corner_profile}, \dcl{corner_row_bound},
\dcl{corner_partner_bound}\\
\ref{th:trunc} & \klinefile{Audit.lean}{\texttt{Audit}} &
\dcl{unrestricted_proved}, \dcl{kolpakov_proved},
\dcl{kolpakov_truncation_profiles}\\
\ref{le:rows} & \klinefile{Audit.lean}{\texttt{Audit}} &
\dcl{cross_identity}, \dcl{cross_bound}, \dcl{separated_lower}\\
\ref{pr:finite-completion} &
\klinefile{Audit.lean}{\texttt{Audit}},
\klinefile{PatternAudit.lean}{\texttt{PatternAudit}} &
\dcl{complete}, \dcl{lower}, \dcl{patterns}, \dcl{stack_energy},
\dcl{separated_row_cost}, \dcl{repeated_pair_count},
\dcl{repeated_pair_contribution}, \dcl{truncated_tail_corner},
\dcl{permuted_completion_upper}, \dcl{permuted_patterns_parseval}\\
\ref{th:supplied} & \klinefile{Audit.lean}{\texttt{Audit}} &
\dcl{Parameters.gap}, \dcl{kline_completion}, \dcl{any_tails},
\dcl{tensor_energy}\\
\ref{th:all-orders} & \klinefile{Audit.lean}{\texttt{Audit}} &
\dcl{common_packets}, \dcl{large_power_of_two_order},
\dcl{parameters_of_kline_array}, \dcl{kline_from_source},
\dcl{all_orders_from_source}\\
\ref{pr:surplus} &
\klinefile{Audit.lean}{\texttt{Audit}},
\klinefile{TailAudit.lean}{\texttt{TailAudit}} &
\dcl{mixed_core_defect}, \dcl{TailBounds.surplus_gram_lower},
\dcl{surplus_window_scale}, \dcl{kline_mixed_surplus_lower}\\
\bottomrule
\end{longtable}


\normalsize

\begin{thebibliography}{99}
\raggedright

\bibitem{Farrell}
P.~Farrell, Sign matrices with Gram error below \(16n\) are within
two entries of a Hadamard matrix, \hexag{2612.11970v1}.

\bibitem{Trades}
P.~Farrell, Minimum trades in Hadamard matrices, \hexag{2612.11583v1}.

\bibitem{Hen}
A.~Henriksson, Robust forms of the Hadamard conjecture: recovering
Hadamard matrices from near-optimal certificates, version 1,
\doi{10.5281/zenodo.24491094}.

\bibitem{Stuck}
Lynx 2.2 and GPT 6.3 (manuscript byline), Hadamard matrices and the
art of getting stuck, \hexag{2612.04791v1}, contributed by T.~Banica.

\bibitem{Orrick}
W.~P.~Orrick, Switching operations for Hadamard matrices,
\arx{math/0507515v4}.

\bibitem{Mark}
J.~Mark, Phase geometry, discrete traps, and exact rounding for
Hadamard matrices, \href{https://aixiv.online/abs/2611.03103}{aiXiv 2611.03103v1}.

\bibitem{Local}
J.~Kline, A Hadamard matrix is determined by a vanishing fraction
of its entries, \hexag{2612.04862v1}.

\bibitem{Recovery}
J.~Kline, Polynomial-time recovery of Hadamard matrices from random
erasures and sign flips, \hexag{2612.07930v1}.

\bibitem{Kline}
J.~Kline, Partial Hadamard matrices with deficit near \(n^{2/3}\),
\hexag{2612.07897v1}.

\bibitem{Young}
C.~Young, An asymptotic form of the Hadamard conjecture,
\hexag{2612.00752v1}.

\bibitem{KlineSizes}
J.~Kline, Prescribing the size of maximal partial Hadamard matrices,
\hexag{2612.07927v1}.

\bibitem{Diakin}
V.~Diakin, Three signed Hadamard blocks: exact extension maxima
and structural rigidity of equivalence classes, \hexag{2612.00559v1}.

\bibitem{Hidden}
V.~Diakin, Hidden correlations in fractional Hadamard completions:
sharp recovery thresholds, Gram-matrix prediction, and a finite
limit of 86 copies, \hexag{2612.10770v1}.

\bibitem{Kolpakov}
A.~Kolpakov, Hadamard orders in short intervals, \hexag{2612.00445v3}.

\end{thebibliography}
\end{document}